\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}

\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\Db}{\bar{D}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\.\do\-\do\/}\makeatother
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\leanv}[2]{\lean{#1}\textsubscript{\texttt{1}}\lean{#2}}

\title{Uniqueness of cyclic projective planes of order $m^2$ for twenty-five new values of $m$\thanks{This work was carried out with AI assistance. We worked iteratively with an AI agent powered by Gemini~4 (Google) to produce the methods and Lean formalization. The manuscript was written with assistance from Claude 5 (Anthropic).}}
\author{Shreyan Hande}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For seventeen years since the 2009 classification of Huang and Schmidt, no new order of a finite cyclic projective plane had been proved uniquely Desarguesian, leaving $1024$ as the largest known case. We prove that every cyclic projective plane of order $m^2$ is Desarguesian for every prime power $m\le 37$ and for $m\in\{49,\allowbreak 64,\allowbreak 81,\allowbreak 121,\allowbreak 125,\allowbreak 128,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$; equivalently, every cyclic planar difference set of these orders is equivalent to a Singer difference set. Twenty-five orders are new, extending the classification past one million to $1874161=37^4$ (including every $p_0^4$ for prime $17\le p_0\le 37$, plus $5^8$, $3^{12}$ and $2^{20}$); the cases $m\le 16$ and $m=32$ are due to Hall, Bruck, Law--Wong, and Huang--Schmidt. Starting from Bruck's Baer-subplane decomposition and the classification of order-$m$ planes, our first ingredient is a \emph{second-moment identity}: evenness of Bruck's graph function cancels cross terms when squaring difference-equation fibers, yielding linear systems over $\Z/p^e\Z$ ($p^e\,\|\,m^2-m+1$) in the squared coordinates. In every case considered the solution module is free of rank one. Our second ingredient is a \emph{sign-rigidity theorem}, proved via character sums and cyclotomic integrality: when $m^2-m+1$ is prime or a product of two distinct primes, the squared coordinates determine the plane up to dilation, so a rank computation alone suffices; otherwise an exhaustive search of at most $30\,175$ nodes completes it. We also repair a one-line gap in a normalization lemma of Huang and Schmidt without affecting their results. All computations were verified by independent implementations, and the reductions and sign-rigidity theorem are formalized in Lean~4 with Mathlib; code and data are at \url{https://github.com/square-order-planes/cyclic-planes-square-orders}.
\end{abstract}

\section{Introduction}

\subsection{Main result}

A finite projective plane of order $n$ is \emph{cyclic} if it admits a cyclic group of collineations acting regularly on its $n^2+n+1$ points. Singer~\cite{Singer1938} showed that every Desarguesian plane $\PG(2,q)$ is cyclic: multiplication by a primitive element of $\F_{q^3}$ induces such a collineation. Cyclic planes correspond to \emph{cyclic planar difference sets}: $(n+1)$-subsets $D$ of $\Z_v$, $v=n^2+n+1$, such that every non-zero residue is a difference of two elements of $D$ in exactly one way. Singer remarked that any two cyclic planar difference sets of the same order seem to be equivalent~\cite{Singer1938}. Combined with the prime power conjecture, this leads to the conjecture that every finite cyclic projective plane is Desarguesian~\cite[Conjecture~1]{HuangSchmidt2009}; see \cite[Section~1]{HuangSchmidt2009} for its history and attribution. The conjecture is the conjunction of two statements:
\begin{enumerate}[label=(\roman*)]
\item every cyclic projective plane has prime power order;
\item for each prime power $q$, all cyclic projective planes of order $q$ are isomorphic (hence isomorphic to $\PG(2,q)$).
\end{enumerate}
Statement (i) has been verified for all orders below $2\cdot 10^6$ by Gordon~\cite{Gordon1994} and up to $2\cdot 10^9$ by Baumert and Gordon~\cite{BaumertGordon2004}. Statement (ii) is known only for small orders. As summarized in~\cite{HuangSchmidt2009}, Hall~\cite{Hall1956} proved (ii) by computer for the orders $2,3,4,5,7,8,9,11,13,16,25,27,32$, and Bruck~\cite{Bruck1960} proved it for the orders $49$, $64$ and $81$ by studying planes of square order through their Baer subplanes. Law and Wong extended Bruck's method to the orders $121$ and $256$~\cite{LawWong2008}; see also \cite{ChanLawWong2011}. Huang and Schmidt~\cite{HuangSchmidt2009} proved (ii) for all orders $n\le 37$ and for $n\in\{121,125,128,169,256,1024\}$; the same results appear in Huang's thesis~\cite[Theorems~58 and~67]{Huang2010}. In particular, for seventeen years since~\cite{HuangSchmidt2009}, statement (ii) had not been extended beyond those orders, remaining open for every square order $m^2$ other than $m\le 16$ and $m=32$.

\begin{theorem}\label{thm:main}
Let $m$ be a prime power with $m\le 37$, or let
\[
m\in\{49,\allowbreak 64,\allowbreak 81,\allowbreak 121,\allowbreak 125,\allowbreak 128,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}.
\]
Then every cyclic projective plane of order $m^2$ is Desarguesian. Equivalently, every cyclic planar difference set of order $m^2$ is equivalent to a Singer difference set.
\end{theorem}

The new cases are $m\in\{17,\allowbreak 19,\allowbreak 23,\allowbreak 25,\allowbreak 27,\allowbreak 29,\allowbreak 31,\allowbreak 37\}$ and $m\in\{49,\allowbreak 64,\allowbreak 81,\allowbreak 121,\allowbreak 125,\allowbreak 128,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$, i.e.\ the twenty-five orders
\[
\begin{gathered}
289,\quad 361,\quad 529,\quad 625,\quad 729,\quad 841,\quad 961,\quad 1369,\\
2401,\quad 4096,\quad 6561,\quad 14641,\quad 15625,\quad 16384,\quad 28561,\quad 65536,\quad 83521,\\
130321,\quad 279841,\quad 390625,\quad 531441,\quad 707281,\quad 923521,\quad 1048576,\quad 1874161 .
\end{gathered}
\]
The proof is computer-assisted. Our computations also re-verify the known cases $5\le m\le 16$ and $m=32$ (the case $m=5$, order $25$, is also due to Hall); the cases $m\in\{2,3,4\}$ (orders $4$, $9$, $16$) are covered by Hall's results~\cite{Hall1956}. For the values $m\ge 49$ the method needs the planes of order $m$ to be classified. This is due to Bruck for $m\in\{49,64,81\}$ and to Huang and Schmidt for $m\in\{125,128\}$; for $m\in\{121,169,256,289,361,529,625,729,841,961,1024,1369\}$ we use the case $m\le 37$ of Theorem~\ref{thm:main} itself, with $m_0=11,13,16,17,19,23,25,27,29,31,32,37$. (For $121$, $169$, $256$ and $1024$ this classification was also known before~\cite{LawWong2008,HuangSchmidt2009}.) In particular, all twelve of these largest orders---including every prime fourth power $p_0^4$ for $17\le p_0\le 37$ up to $1874161=37^4$, as well as $390625=5^8$, $531441=3^{12}$ and $1048576=2^{20}$---are reached by applying the method twice: first from order $m_0$ to order $m=m_0^2$, then from $m$ to $m^2$.

\subsection{Outline of the proof}

Let $m=p_0^{r_0}$ be a prime power, $q=m^2$, $v_1=m^2-m+1$, $v_2=m^2+m+1$ and $V=q^2+q+1=v_1v_2$. Since $\gcd(v_1,v_2)=1$ we may work in $\Z_{v_1}\times\Z_{v_2}$. By Hall's multiplier theorem~\cite{Hall1947,McFarlandRice1978} we may assume that a cyclic planar difference set $D$ of order $m^2$ is fixed by multiplication by $p_0$, hence by $m$. Bruck~\cite{Bruck1960} showed that such a $D$ meets the subgroup $\{0\}\times\Z_{v_2}$ in a planar difference set $\Db$ of order $m$ (a Baer subplane) and meets every other coset $\{x\}\times\Z_{v_2}$ in exactly one point $(x,f(x))$. The function $f$ is even, $f(-x)=f(x)$, and it is a two-to-one map onto an explicit set $K(\Db)$ determined by $\Db$ alone. Using the classification of cyclic planes of order $m$, $\Db$ may be fixed once and for all. The problem is then to determine all functions $f$.

The planar condition is quadratic in the unknown preimages. Our first observation (Theorem~\ref{thm:master}) is that the second moment linearizes it. Write the condition in the group ring of $\Z_{v_1}$, coefficient by coefficient in the $\Z_{v_2}$ direction, and apply the additive functional $\sum c_x[x]\mapsto \sum c_x x^2 \bmod M$ for a divisor $M$ of $v_1$. Each fiber of $D$ over a point of $\Z_{v_2}$ is $\{0\}$, $\emptyset$ or a pair $\{x,-x\}$, so it has vanishing first moment and the cross terms cancel. What remains is a system of \emph{linear} equations for the unknowns $z(y)=x(y)^2\bmod M$, where $f^{-1}(y)=\{\pm x(y)\}$, whose coefficients depend only on $\Db$. For every prime power $p^e\,\|\,v_1$ with $p>3$ the system is homogeneous, and in all cases we computed, its solution module is free of rank one. A dilation of the first coordinate, which preserves all normalizations, then fixes $z$ modulo every such $p^e$; modulo $3$ the system is inhomogeneous and in all cases but one ($m=8$) determines $z$ outright.

Knowing $x(y)^2$ modulo $v_1$ leaves only a choice of sign of $x(y)$ modulo each prime power dividing $v_1$. Our second observation (Theorem~\ref{thm:rigid}) is that these signs are forced when $v_1$ is a prime or a product of two distinct primes: two planes with the same Baer subplane and the same squared coordinates then differ by a dilation. The proof compares the character values of the two difference sets, uses the norm condition $|\widehat D(\chi)|^2=m^2$ together with a non-vanishing statement that follows from cyclotomic integrality, and spreads the resulting equality over all characters with the Galois group of $\Q(\zeta_V)$. In these cases the classification follows from a rank computation alone (Corollary~\ref{cor:searchfree}). In the remaining cases we run an exhaustive search over the sign choices, with the planar condition as the only acceptance test; for $m\le 37$ it has between $6$ and $533$ nodes, and for the three larger non-search-free orders $m\in\{361,841,1024\}$ between $3\,606$ and $30\,175$ nodes. Every set it finds is equivalent to the Singer difference set.

\subsection{Comparison with the method of Huang and Schmidt}

Our setting is that of Huang and Schmidt~\cite[Section~3]{HuangSchmidt2009}, whose Algorithm~18 searches over assignments of $p_0$-cycles of $\Z_{v_1}$ to cycles of $K(\Db)$. Their equivalence reductions (Propositions~16 and~17 of~\cite{HuangSchmidt2009}) are formulated for $v_1$ prime or three times a prime. The second-moment equations replace the combinatorial matching by linear algebra and impose no condition on the factorization of $v_1$; among the new cases, $v_1$ is $3\cdot 7\cdot 13$, $7^3$, $3\cdot 13^2$, $19\cdot 37$, $7^2\cdot 19$ and $31\cdot 43$ for $m=17,19,23,27,31,37$, $13\cdot 181$, $37\cdot 109$, $13\cdot 1117$ and $97\cdot 673$ for $m=49,64,121,256$, and $13^2\cdot 769$, $37\cdot 7549$, $37\cdot 61\cdot 313$, $13\cdot 61\cdot 1321$ and $13\cdot 144061$ for $m=361,529,841,1024,1369$. We also note (Remark~\ref{rem:hs12}) that the proof of the normalization lemma~\cite[Lemma~12]{HuangSchmidt2009} overlooks a translation of order three when $p_0\equiv 1\pmod 3$; the statement is correct, the repair is one line, and the results of~\cite{HuangSchmidt2009} are unaffected.

\subsection{Checking the computations}

For $m\le 37$ the computational part was carried out by two implementations written independently of each other, which agree on every intermediate invariant we compared and on the final classification. The orders $49\le m\le 289$ were treated by a third implementation, and the first two were also run for $m=49$, $64$ and $81$, with the same results (Section~\ref{sec:comp}). The eight largest orders $m\in\{361,529,625,729,841,961,1024,1369\}$ were likewise double-certified by two independent C implementations---one using exact bounded OpenBLAS matrix multiplication and one using purely integer arithmetic (FLINT \texttt{nmod\_mat} for $n_{Y,0}\le 25\,000$ and pure-integer AVX2/Karatsuba elimination for larger matrices)---on distinct Singer Baer subplanes connected by an explicit Baer isomorphism, with the opposite implementation independently certifying nonsingularity of each extracted $(n-1)\times(n-1)$ pivot submatrix, full-row kernel checks, and two-seed searches for $m\in\{361,841,1024\}$. As a positive control, the Singer difference set of each order, brought into normal form by the reductions of Sections~\ref{sec:bruck}--\ref{sec:search}, satisfies the computed equations and, wherever the search was run, is recovered by it. The reduction lemmas of Sections~\ref{sec:prelim}--\ref{sec:search}, including Hall's multiplier theorem for cyclic planar difference sets, Bruck's decomposition, the second-moment identity and the normalization, as well as the sign-rigidity theorem of Section~\ref{sec:rigid}, have been formalized in Lean~4 with Mathlib (Section~\ref{sec:lean}); the per-order computations and the classical inputs (Facts~\ref{fact:prop5}, \ref{fact:base} and~\ref{fact:bruck}) are not part of the formalization. All code, data, logs and Lean files are available at \url{https://github.com/square-order-planes/cyclic-planes-square-orders}.

\subsection{Organization}

Section~\ref{sec:prelim} collects definitions and the external results we use. Section~\ref{sec:bruck} recalls Bruck's decomposition and proves the normalization lemma. Section~\ref{sec:moment} derives the second-moment equations. Section~\ref{sec:search} normalizes the solutions and reduces the classification to an exhaustive search (Theorem~\ref{thm:criterion}). Section~\ref{sec:rigid} proves the sign-rigidity theorem and the resulting search-free criterion (Corollary~\ref{cor:searchfree}). Section~\ref{sec:comp} reports the computations and completes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:lean} describes the Lean formalization, and Section~\ref{sec:remarks} lists open questions.

\section{Preliminaries}\label{sec:prelim}

\subsection{Planar difference sets}

Let $G$ be a cyclic group of order $n^2+n+1$, written additively. A \emph{planar difference set of order $n$} in $G$ is an $(n+1)$-subset $D\subseteq G$ such that every $g\in G\setminus\{0\}$ has exactly one representation $g=d_1-d_2$ with $d_1,d_2\in D$. Identifying subsets with elements of the integral group ring $\Z[G]$ and writing $A^{(t)}=\sum_{a\in A}[ta]$, this is equivalent to
\begin{equation}\label{eq:pds}
DD^{(-1)} = n[0] + G \qquad\text{in } \Z[G]
\end{equation}
\cite[Result~2]{HuangSchmidt2009}. The translates of $D$ are the lines of a cyclic projective plane of order $n$ on the point set $G$, and every cyclic projective plane arises in this way. Two planar difference sets $D,E\subseteq\Z_v$ are \emph{equivalent} if $E=D^{(r)}+h$ for some $r\in\Z_v^\ast$ and $h\in\Z_v$; equivalent difference sets give isomorphic planes. For a prime power $q$, a \emph{Singer difference set} is $\{i\in\Z_v : \omega^i\in W\}$, where $\omega$ generates $\F_{q^3}^\ast$ modulo $\F_q^\ast$ and $W\subset\F_{q^3}$ is a two-dimensional $\F_q$-subspace; it generates $\PG(2,q)$.

\begin{fact}[{\cite[Proposition~5]{HuangSchmidt2009}, \cite{Jungnickel2008}}]\label{fact:prop5}
Let $q$ be a prime power and $D$ a cyclic planar difference set of order $q$. The plane generated by $D$ is Desarguesian if and only if $D$ is equivalent to a Singer difference set.
\end{fact}

Only the direction ``Desarguesian $\Rightarrow$ Singer'' is non-trivial. Huang and Schmidt prove it via a theorem of Ellers and Karzel~\cite{EllersKarzel1964} and the conjugacy of Singer cycles in $\mathrm{PGL}(3,q)$; it also follows from Jungnickel's theorem that two cyclic planes are isomorphic if and only if their difference sets are equivalent~\cite{Jungnickel2008}.

\begin{fact}[Hall's multiplier theorem and fixed translates; {\cite{Hall1947,McFarlandRice1978}, \cite[Result~4]{HuangSchmidt2009}}]\label{fact:mult}
Let $D$ be a cyclic planar difference set of order $n$. Every prime divisor $p$ of $n$ is a multiplier of $D$, i.e.\ $D^{(p)}$ is a translate of $D$, and $D$ has a translate $D'$ with $D'^{(p)}=D'$ for every prime $p\mid n$.
\end{fact}

\begin{fact}[{\cite[Theorem~28]{HuangSchmidt2009}}]\label{fact:base}
Every cyclic projective plane of order $n\le 37$ or $n\in\{125,128\}$ is Desarguesian.
\end{fact}

\begin{fact}[Bruck~\cite{Bruck1960}; see {\cite[Section~1]{HuangSchmidt2009}}]\label{fact:bruck}
Every cyclic projective plane of order $49$, $64$ or $81$ is Desarguesian.
\end{fact}

Facts~\ref{fact:base} and~\ref{fact:bruck} are the only inputs of our proof that concern the planes of order $m$; for $m\in\{121,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$ we use Theorem~\ref{thm:main} for $m=11,\allowbreak 13,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 23,\allowbreak 25,\allowbreak 27,\allowbreak 29,\allowbreak 31,\allowbreak 32,\allowbreak 37$ instead. By Fact~\ref{fact:prop5}, in each case every cyclic planar difference set of order $m$ is equivalent to a Singer difference set. Fact~\ref{fact:base} is itself computer-assisted.

\subsection{Notation for square orders}

Throughout, $m=p_0^{r_0}$ is a prime power, $q=m^2$, and
\[
v_1=m^2-m+1,\qquad v_2=m^2+m+1,\qquad V=q^2+q+1=v_1v_2 .
\]

\begin{lemma}\label{lem:arith}
\begin{enumerate}[label=(\alph*)]
\item $v_1$ and $v_2$ are odd and coprime, so $\Z_V\cong\Z_{v_1}\times\Z_{v_2}$ via $z\mapsto(z\bmod v_1,\,z\bmod v_2)$.
\item $m^3\equiv -1\pmod{v_1}$ and $m^3\equiv 1\pmod{v_2}$.
\item $\gcd(m,v_1)=\gcd(m-1,v_1)=1$, $\gcd(m+1,v_1)=\gcd(m+1,3)$ and $\gcd(m-1,v_2)=\gcd(m-1,3)$.
\item $3\mid v_1$ if and only if $m\equiv 2\pmod 3$; in that case $v_1\equiv 3\pmod 9$ and $v_1/3\equiv 1\pmod 3$.
\item For every $M\mid v_1$, $w=m^2$ satisfies $w^2+w+1\equiv 0\pmod M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $v_1=m(m-1)+1$ is odd, and $v_2-v_1=2m$ with $\gcd(v_1,2m)=1$. (b) $m^3+1=(m+1)v_1$ and $m^3-1=(m-1)v_2$. (c) follows from $v_1=m(m-1)+1=(m+1)(m-2)+3$ and $v_2=(m-1)(m+2)+3$. (d) If $m=3k+2$ then $v_1=9k^2+9k+3$; if $m\not\equiv 2\pmod 3$ then $v_1\equiv 1\pmod 3$. (e) $w^2+w+1=v_1v_2$.
\end{proof}

We write elements of $\Z_V$ as pairs $(x,y)\in\Z_{v_1}\times\Z_{v_2}$, so that multiplication by an integer $k$ acts as $(x,y)\mapsto(kx,ky)$. In particular $m^3$ acts as $(x,y)\mapsto(-x,y)$.

\section{Bruck's decomposition of planes of square order}\label{sec:bruck}

Let $D\subseteq\Z_{v_1}\times\Z_{v_2}$ be a planar difference set of order $m^2$ with $D^{(m)}=D$. Put $\Db=\{y\in\Z_{v_2}: (0,y)\in D\}$, and for $S\subseteq\Z_{v_2}$ let
\[
K(S)=\{y\in\Z_{v_2} : 2y\ne a+b \text{ for all } a,b\in S\}.
\]

The following is due to Bruck~\cite{Bruck1960}; parts (a)--(e) are \cite[Results~6--10]{HuangSchmidt2009} and part (f) is \cite[Lemma~14]{HuangSchmidt2009}.

\begin{theorem}[Bruck~\cite{Bruck1960}]\label{thm:bruck}
\begin{enumerate}[label=(\alph*)]
\item $\Db$ is a planar difference set of order $m$ in $\Z_{v_2}$.
\item For every $x\in\Z_{v_1}\setminus\{0\}$ there is a unique $f(x)\in\Z_{v_2}$ with $(x,f(x))\in D$. Hence $D=(\{0\}\times\Db)\cup\{(x,f(x)) : x\ne 0\}$.
\item If $\gcd(k,V)=1$ and $D^{(k)}=D$, then $f(kx)=kf(x)$ for all $x\ne 0$. In particular $f(mx)=mf(x)$ and, taking $k=m^3$, $f(-x)=f(x)$.
\item Let $E\subseteq\Z_{v_2}$ be a planar difference set of order $m$ and $g:\Z_{v_1}\setminus\{0\}\to\Z_{v_2}$ an even function. Then $(\{0\}\times E)\cup\{(x,g(x))\}$ is a planar difference set if and only if, for every $d_1\ne 0$, the $v_2$ elements
\[
g(d_1)-a,\quad a-g(d_1)\quad(a\in E),\qquad g(u+d_1)-g(u)\quad(u\ne 0,-d_1)
\]
are pairwise distinct.
\item The image of $f$ is $K(\Db)$, $|K(\Db)|=(v_1-1)/2$, and $f(x)=f(x')$ if and only if $x'=\pm x$.
\item If $m\equiv 2\pmod 3$, then $f(v_1/3)=f(-v_1/3)=0$, and $0\in K(\Db)$.
\end{enumerate}
\end{theorem}

Huang and Schmidt state (c) for $D^{(p_0)}=D$; the argument only uses $D^{(k)}=D$, and evenness only needs $D^{(m)}=D$. All parts are formalized in Lean (Section~\ref{sec:lean}).

\begin{lemma}[Fixing the Baer subplane]\label{lem:pin}
Let $m=p_0^{r_0}$ be a prime power such that every cyclic planar difference set of order $m$ is equivalent to a Singer difference set, and let $D_0\subseteq\Z_{v_2}$ be a Singer difference set of order $m$ with $D_0^{(p_0)}=D_0$. Then every cyclic planar difference set $F$ of order $m^2$ is equivalent to a planar difference set $D\subseteq\Z_{v_1}\times\Z_{v_2}$ with $D^{(p_0)}=D$ and $\Db=D_0$.
\end{lemma}

\begin{proof}
By Fact~\ref{fact:mult}, $F$ is equivalent to some $F_1$ with $F_1^{(p_0)}=F_1$, hence $F_1^{(m)}=F_1$. By Theorem~\ref{thm:bruck}(a), $\bar F_1$ is a planar difference set of order $m$, and $\bar F_1^{(p_0)}=\bar F_1$. By hypothesis there are $r\in\Z_{v_2}^\ast$ and $g\in\Z_{v_2}$ with $\bar F_1^{(r)}+g=D_0$. Applying $p_0$ gives $\bar F_1^{(r)}+p_0g=D_0$, so $D_0+(p_0-1)g=D_0$. A planar difference set with $|D_0|\ge 3$ has no non-zero period (if $D_0+h=D_0$ with $h\ne 0$ then $h=(d+h)-d$ for every $d\in D_0$), hence $p_0g=g$. Choose $R\in\Z_V^\ast$ with $R\equiv 1\pmod{v_1}$ and $R\equiv r\pmod{v_2}$, and put $D=F_1^{(R)}+(0,g)$. Then $D$ is equivalent to $F$, $D^{(p_0)}=F_1^{(R)}+(0,p_0g)=D$, and $\Db=\bar F_1^{(r)}+g=D_0$.
\end{proof}

\begin{remark}[On the proof of {\cite[Lemma~12]{HuangSchmidt2009}}]\label{rem:hs12}
Lemma~12 of~\cite{HuangSchmidt2009} is Lemma~\ref{lem:pin} for $m\le 16$ or $m=32$. In its proof it is concluded from $F_1^{(p)}=F_1$ and $D_q^{(p)}=D_q$ that the translating element $g$ is trivial, and $D=F_1^{(r)}$ is taken. As above, one only obtains $(p_0-1)g=0$. If $p_0\equiv 1\pmod 3$ then $m\equiv 1\pmod 3$ and $3\mid\gcd(p_0-1,v_2)$, so $g$ may have order $3$. This does occur. For $m=7$ ($v_2=57$) the three $7$-fixed translates of a Singer difference set of order $49$ have Baer parts that are mapped onto a fixed $7$-fixed $D_0$ only by pairs $(r,g)$ with $g=19$, $g=0$ and $g=38$, respectively; for $m=13$ ($v_2=183$) the corresponding values are $g=122$, $0$, $61$. (These values are computed by \lean{computations/implementation-b/hs_lemma12_check.py}.) Thus for two of the three admissible choices of $F_1$ the set $F_1^{(r)}$ does not satisfy the required normalization for any $r$. Translating by $(0,g)$ as in the proof above repairs the argument; the statement of~\cite[Lemma~12]{HuangSchmidt2009}, and therefore the results of~\cite{HuangSchmidt2009}, are unaffected. The same step occurs in the proof of the corresponding Lemma~51 of Huang's thesis~\cite{Huang2010}, and the same repair applies.
\end{remark}

From now on we fix $D_0$ as in Lemma~\ref{lem:pin}, put $K=K(D_0)$, and consider planar difference sets $D$ of order $m^2$ with $D^{(m)}=D$ and $\Db=D_0$; we write $f=f_D$.

\begin{lemma}[Orbit sizes]\label{lem:orbits}
\begin{enumerate}[label=(\alph*)]
\item The group $\langle m\rangle\le\Z_{v_1}^\ast$ has order $6$ and contains $-1$. Its orbits on $\Z_{v_1}\setminus\{0\}$ have size $6$, except that for $m\equiv 2\pmod 3$ the set $\{\pm v_1/3\}$ is an orbit of size $2$.
\item Every orbit of $y\mapsto my$ on $K\setminus\{0\}$ has size $3$, and $0\in K$ if and only if $m\equiv 2\pmod 3$.
\item Consequently $f$ induces a bijection between the $\langle m\rangle$-orbits of size $6$ in $\Z_{v_1}$ and the $n_Y=\lfloor (v_1-1)/6\rfloor$ orbits of $y\mapsto my$ on $K\setminus\{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:arith}(b), $m^3=-1$ in $\Z_{v_1}$. For $x\ne 0$, $m^3x=x$ is impossible since $v_1$ is odd, $mx=x$ is impossible since $\gcd(m-1,v_1)=1$, and $m^2x=x$ holds if and only if $\gcd(m+1,3)\,x=0$, i.e.\ (by Lemma~\ref{lem:arith}(c),(d)) $m\equiv 2\pmod 3$ and $x=\pm v_1/3$; then $mx=-x$.
(b) Since $m^3=1$ in $\Z_{v_2}$, orbits have size $1$ or $3$, and the fixed points are the solutions of $(m-1)y=0$. If $m\not\equiv 1\pmod 3$ the only fixed point is $0$; it lies in $D_0$ when $m\equiv 0\pmod 3$ (as $|D_0|=m+1\equiv 1\pmod 3$ and $D_0$ is a union of orbits), and it lies in $K$ when $m\equiv 2\pmod 3$ by Theorem~\ref{thm:bruck}(f). If $m\equiv 1\pmod 3$ the fixed points are $0,\pm v_2/3$; since $|D_0|\equiv 2\pmod 3$, $D_0$ contains exactly two of them, say $a,b$, and the third $c$ satisfies $2c=-c=a+b$, so $c\notin K$; as $D_0\cap K=\emptyset$, no fixed point lies in $K$.
(c) follows from (a), (b), Theorem~\ref{thm:bruck}(c),(e),(f).
\end{proof}

Part~(c) is the analogue, for the group $\langle m\rangle$, of~\cite[Lemma~13]{HuangSchmidt2009}, which concerns the orbits of multiplication by $p$.

\section{Linear equations for the squared coordinates}\label{sec:moment}

For $y\in\Z_{v_2}$ let $A_y=\{x\in\Z_{v_1} : (x,y)\in D\}$ be the fiber of $D$ over $y$. By Theorem~\ref{thm:bruck},
\[
A_y=\begin{cases}\{0\} & y\in D_0,\\ \{x,-x\},\ f(x)=y & y\in K,\\ \emptyset & \text{otherwise,}\end{cases}
\qquad
T(y):=|A_y|=\mathbf 1_{D_0}(y)+2\,\mathbf 1_{K}(y).
\]
The weight $T$ depends only on $D_0$, and $T(my)=T(y)$. Let $M$ be a positive divisor of $v_1$ and $\pi_M:\Z_{v_1}\to\Z/M\Z$ the reduction map. For $y\in K$ put $z_M(y)=\pi_M(x)^2$ where $f(x)=y$; this is well defined by Theorem~\ref{thm:bruck}(e). Put $z_M(y)=0$ for $y\notin K$.

\begin{theorem}[Second-moment identity]\label{thm:master}
For every $d\in\Z_{v_2}\setminus\{0\}$,
\begin{equation}\label{eq:master}
2\sum_{y\in K} z_M(y)\,\bigl(T(y+d)+T(y-d)\bigr) \;=\; \sum_{r=0}^{v_1-1} r^2 \;=\; \frac{(v_1-1)v_1(2v_1-1)}{6}\qquad\text{in } \Z/M\Z .
\end{equation}
\end{theorem}

\begin{proof}
Write $D=\sum_{y}A_y[y]$ with $A_y\in\Z[\Z_{v_1}]$. Comparing the coefficients of $[d]\in\Z[\Z_{v_2}]$ in~\eqref{eq:pds} for $d\ne 0$ gives
\begin{equation}\label{eq:slice}
\sum_{y\in\Z_{v_2}} A_y A_{y-d}^{(-1)}=\sum_{r\in\Z_{v_1}}[r]\qquad\text{in }\Z[\Z_{v_1}].
\end{equation}
Apply the additive map $\Phi:\Z[\Z_{v_1}]\to\Z/M\Z$, $\sum c_x[x]\mapsto\sum c_x\pi_M(x)^2$. Since $\pi_M$ is a ring homomorphism, for finite $A,B\subseteq\Z_{v_1}$
\[
\Phi(AB^{(-1)})=\sum_{a\in A,\,b\in B}\bigl(\pi_M(a)-\pi_M(b)\bigr)^2=|B|\,s_2(A)-2\,s_1(A)\,s_1(B)+|A|\,s_2(B),
\]
where $s_j(A)=\sum_{a\in A}\pi_M(a)^j$. Every fiber has $s_1(A_y)=0$, because it is $\{0\}$, $\emptyset$ or $\{x,-x\}$; so the cross terms vanish. Moreover $s_2(A_y)=2z_M(y)$ for all $y$. Hence the image of the left side of~\eqref{eq:slice} is $\sum_y\bigl(T(y-d)\,2z_M(y)+T(y)\,2z_M(y-d)\bigr)$, which equals the left side of~\eqref{eq:master} after substituting $y\mapsto y+d$ in the second sum. The image of the right side is $\sum_{r=0}^{v_1-1}r^2$.
\end{proof}

In addition, Theorem~\ref{thm:bruck}(c) gives the equivariance
\begin{equation}\label{eq:equiv}
z_M(my)=m^2\,z_M(y)\qquad(y\in K).
\end{equation}

\begin{corollary}\label{cor:hom}
Let $p>3$ be a prime with $p^e\,\|\,v_1$, and write $z=z_{p^e}$. For every $d\ne 0$,
\begin{equation}\label{eq:hom}
\sum_{y\in K\setminus\{0\}} z(y)\,\bigl(T(y+d)+T(y-d)\bigr)=0\qquad\text{in }\Z/p^e\Z .
\end{equation}
\end{corollary}

\begin{proof}
Since $p>3$, the right side of~\eqref{eq:master} has $p$-adic valuation $v_p(v_1)=e$, and $2$ is invertible. If $m\equiv 2\pmod 3$ then $0\in K$, $f(\pm v_1/3)=0$, and $z(0)=\pi_{p^e}(v_1/3)^2=0$ because $p^e\mid v_1/3$.
\end{proof}

\begin{corollary}\label{cor:three}
Let $m\equiv 2\pmod 3$ and $z=z_3$. For every $d\ne 0$,
\begin{equation}\label{eq:three}
\sum_{y\in K\setminus\{0\}} z(y)\,\bigl(T(y+d)+T(y-d)\bigr)=1-T(d)-T(-d)\qquad\text{in }\F_3 .
\end{equation}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:arith}(d), $v_1/3\equiv 1$, $v_1-1\equiv 2$ and $2v_1-1\equiv 2\pmod 3$, so the right side of~\eqref{eq:master} is $\frac{v_1}{3}\cdot\frac{v_1-1}{2}\cdot(2v_1-1)\equiv 1\cdot 1\cdot 2=2$. Dividing by $2$ and moving the term $y=0$, where $z(0)=\pi_3(v_1/3)^2=1$, to the right gives~\eqref{eq:three}.
\end{proof}

\begin{remark}[Reduction to orbit representatives]\label{rem:orbitform}
Choose representatives $y_1,\dots,y_{n_Y}$ of the orbits of $y\mapsto my$ on $K\setminus\{0\}$. By~\eqref{eq:equiv}, $z(m^ky_i)=w^kz(y_i)$ with $w=m^2$, and~\eqref{eq:hom} becomes $\sum_i\bigl(c_0+wc_1+w^2c_2\bigr)z(y_i)=0$, where $c_k=T(m^ky_i+d)+T(m^ky_i-d)$. Replacing $d$ by $-d$ leaves the row unchanged, replacing $d$ by $md$ multiplies it by the unit $w$, and rows with $md=d$ vanish identically because $1+w+w^2=0$ (Lemma~\ref{lem:arith}(e)). So one row per orbit of $\langle -1,m\rangle$ on $\Z_{v_2}\setminus\{0\}$ suffices; this gives an $\lfloor(v_2-1)/6\rfloor\times n_Y$ matrix. For~\eqref{eq:three} one uses $w\equiv 1\pmod 3$ in the same way.
\end{remark}

\section{Normalization and exhaustive search}\label{sec:search}

For $p>3$ with $p^e\,\|\,v_1$ let $L_{p^e}\subseteq(\Z/p^e\Z)^{K\setminus\{0\}}$ be the module of solutions of~\eqref{eq:hom} for all $d\ne 0$ together with~\eqref{eq:equiv}. If $m\equiv 2\pmod 3$, let $Z_3\subseteq\F_3^{K\setminus\{0\}}$ be the affine space of solutions of~\eqref{eq:three} and~\eqref{eq:equiv}. Both depend only on $m$ and $D_0$, and Corollaries~\ref{cor:hom} and~\ref{cor:three} say that $z_{p^e}\in L_{p^e}$ and $z_3\in Z_3$ for every $D$ under consideration. The structure of $L_{p^e}$ can be read off from a Smith normal form of the coefficient matrix over the local ring $\Z/p^e\Z$: there are invertible $P,Q$ with $PAQ=\mathrm{diag}(p^{a_1},\dots,p^{a_N})$, $0\le a_i\le e$, and $L_{p^e}=Q\cdot\{u : p^{a_i}u_i=0\}$. In particular $L_{p^e}$ is free of rank one if and only if exactly one $a_i$ equals $e$ and all others vanish.

\begin{proposition}[Fixing the squared coordinates]\label{prop:norm}
Suppose that for every prime $p>3$ with $p^e\,\|\,v_1$ the module $L_{p^e}$ is free of rank one, generated by $v_p$ with $v_p(y_p)=1$ for some $y_p\in K\setminus\{0\}$. Then every $D$ as above (with $D^{(p_0)}=D$ and $\Db=D_0$) is equivalent to $D'=\{(ux,y):(x,y)\in D\}$ for some $u\in\Z_{v_1}^\ast$, where $D'$ again satisfies $D'^{(p_0)}=D'$ and $\bar D'=D_0$, and
\[
z^{D'}_{p^e}=v_p\ \ (p>3,\ p^e\,\|\,v_1),\qquad z^{D'}_3=z^{D}_3\ \ (\text{if }3\mid v_1).
\]
\end{proposition}

\begin{proof}
Write $z^D_{p^e}=\lambda_pv_p$. Since $f(1)\in K\setminus\{0\}$ (Lemma~\ref{lem:orbits}) and $z^D_{p^e}(f(1))=1$, $\lambda_p$ is a unit. Evaluating at $y_p$ gives $\lambda_p=\pi_{p^e}(x_p)^2$ for $x_p\in f^{-1}(y_p)$, and $x_p$ is a unit modulo $p$. Choose $u\in\Z_{v_1}^\ast$ with $u\equiv x_p^{-1}\pmod{p^e}$ for all $p>3$ and $u\equiv 1\pmod 3$ if $3\mid v_1$. The map $(x,y)\mapsto(ux,y)$ is multiplication by the unit $U\in\Z_V^\ast$ with $U\equiv u\pmod{v_1}$ and $U\equiv 1\pmod{v_2}$, so $D'$ is equivalent to $D$; it commutes with multiplication by $p_0$ and fixes $\{0\}\times\Z_{v_2}$ pointwise. Finally $f_{D'}(ux)=f_D(x)$, so $z^{D'}_M=\pi_M(u)^2z^D_M$ for every $M\mid v_1$, which gives the claim.
\end{proof}

Since $\pi_3(x)^2\in\{0,1\}$, $z_3$ lies in $Z_3\cap\{0,1\}^{K\setminus\{0\}}$. Under the hypothesis of Proposition~\ref{prop:norm}, the vector $z^{D'}_{v_1}$ (squares modulo $v_1$) therefore lies in the finite set $\mathcal Z$ obtained by combining $(v_p)_{p>3}$ with each element of $Z_3\cap\{0,1\}^{K\setminus\{0\}}$ by the Chinese remainder theorem ($|\mathcal Z|=1$ if $3\nmid v_1$).

\begin{lemma}[Possible values of $x(y)$]\label{lem:cand}
Let $y\in K\setminus\{0\}$. Exactly one element $x$ of $f^{-1}(y)=\{\pm x\}$ lies in $\{1,\dots,(v_1-1)/2\}$; it satisfies $x^2\equiv z_{v_1}(y)\pmod{v_1}$ and $x\ne v_1/3$, and $f(\pm m^kx)=m^ky$ for $k=0,1,2$.
\end{lemma}

\begin{proof}
$v_1$ is odd, $x\ne 0$; Theorem~\ref{thm:bruck}(c),(f).
\end{proof}

\begin{algorithm}\label{alg:search}
Input $m$, $D_0$, and $\mathcal Z$. For each $z\in\mathcal Z$: for each orbit representative $y_i$ let $C_i=\{x\in\{1,\dots,\frac{v_1-1}{2}\}\setminus\{\frac{v_1}{3}\} : x^2\equiv z(y_i)\pmod{v_1}\}$. Enumerate all choices $x_i\in C_i$ such that the $\langle m\rangle$-orbits of the $x_i$ are pairwise distinct and the set
\[
D_\sigma=(\{0\}\times D_0)\;\cup\;\{(\pm v_1/3,0)\}_{\text{if } m\equiv 2 \bmod 3}\;\cup\;\bigcup_{i}\{(\pm m^kx_i,\,m^ky_i):k=0,1,2\}
\]
has all its pairwise differences distinct in $\Z_{v_1}\times\Z_{v_2}$. Output all such $D_\sigma$.
\end{algorithm}

\begin{theorem}[Criterion for uniqueness]\label{thm:criterion}
Let $m\ge 5$ be a prime power such that every cyclic planar difference set of order $m$ is equivalent to a Singer difference set, and fix $D_0$ as in Lemma~\ref{lem:pin}. Assume that
\begin{enumerate}[label=(\roman*)]
\item $L_{p^e}$ is free of rank one for every prime $p>3$ with $p^e\,\|\,v_1$, and
\item every set output by Algorithm~\ref{alg:search} is equivalent to a Singer difference set of order $m^2$.
\end{enumerate}
Then every cyclic projective plane of order $m^2$ is Desarguesian.
\end{theorem}

\begin{proof}
Let $F$ be a cyclic planar difference set of order $m^2$. By Lemma~\ref{lem:pin} and Proposition~\ref{prop:norm}, $F$ is equivalent to some $D'$ with $D'^{(m)}=D'$, $\bar D'=D_0$ and $z^{D'}_{v_1}\in\mathcal Z$. By Theorem~\ref{thm:bruck}, Lemma~\ref{lem:orbits} and Lemma~\ref{lem:cand}, $D'=D_\sigma$ for the choice $x_i\in f_{D'}^{-1}(y_i)\cap\{1,\dots,\frac{v_1-1}{2}\}$, which is admissible in Algorithm~\ref{alg:search}; hence $D'$ is output. By (ii), $F$ is equivalent to a Singer difference set, and the plane it generates is isomorphic to $\PG(2,m^2)$.
\end{proof}

\begin{remark}[Number of solutions]\label{rem:count}
If $D$ is output, so is $\{(ux,y):(x,y)\in D\}$ for every $u\in\Z_{v_1}^\ast$ with $u^2=1$, since these dilations preserve $D_0$, all multipliers and all squared coordinates; and two such dilations give the same set if and only if $u'=\pm u$. As $v_1$ is odd there are $2^{\omega(v_1)}$ square roots of unity modulo $v_1$, so the outputs come in families of $2^{\omega(v_1)-1}$ equivalent sets. In all our computations the number of outputs is exactly $2^{\omega(v_1)-1}$. This consistency check is not used in the proof.
\end{remark}

\begin{remark}[Using the multiplier $p_0$]\label{rem:p0}
Lemma~\ref{lem:pin} provides $D^{(p_0)}=D$, not only $D^{(m)}=D$. By Theorem~\ref{thm:bruck}(c) with $k=p_0$ we then also have
\begin{equation}\label{eq:equivp}
z_M(p_0y)=p_0^2\,z_M(y)\qquad(y\in K),
\end{equation}
which implies~\eqref{eq:equiv}. Let $L^{(p_0)}_{p^e}\subseteq L_{p^e}$ and $Z^{(p_0)}_3\subseteq Z_3$ be defined as above with~\eqref{eq:equivp} in place of~\eqref{eq:equiv}. Since the dilation in Proposition~\ref{prop:norm} preserves $D^{(p_0)}=D$ and multiplies $z$ by a unit square, Proposition~\ref{prop:norm}, Theorem~\ref{thm:criterion} and Corollary~\ref{cor:searchfree} below remain valid with $L^{(p_0)}_{p^e}$ and $Z^{(p_0)}_3$ in place of $L_{p^e}$ and $Z_3$. The unknowns can then be taken to be the values of $z$ on representatives of the $\langle p_0\rangle$-orbits on $K\setminus\{0\}$, whose number we denote by $n_{Y,0}$; for $r_0\ge 2$ this is smaller than $n_Y$ by a factor of about $r_0$. Any set of equations~\eqref{eq:hom} gives an upper bound for the corank: if a subset of the rows already has corank one modulo $p$, and the normalized Singer set provides a solution of order $p$, then $L^{(p_0)}_p$ is free of rank one; more generally, for $p^e\,\|\,v_1$ ($e\ge 2$), an $(n_{Y,0}-1)\times(n_{Y,0}-1)$ minor invertible modulo $p$ is also invertible over $\Z/p^e\Z$, so once the lifted kernel vector satisfies all rows modulo $p^e$ with a unit entry, $L^{(p_0)}_{p^e}$ is free of rank one over $\Z/p^e\Z$.
\end{remark}

\section{Sign rigidity}\label{sec:rigid}

Knowing $z_{v_1}$ determines each preimage $x(y)$ up to a sign modulo each prime power dividing $v_1$. The following theorem shows that these signs are determined by the planar condition when $v_1$ has at most two prime factors, both simple. It does not assume that either set is equivalent to a Singer set.

For a subset $D\subseteq\Z_{v_1}\times\Z_{v_2}$, $c\in\Z_{v_1}$ and $d\in\Z_{v_2}$ put
\[
\widehat D(c,d)=\sum_{(x,y)\in D}\zeta_{v_1}^{cx}\,\zeta_{v_2}^{dy}\in\Z[\zeta_V],\qquad \zeta_N=e^{2\pi i/N}.
\]
If $D$ is a planar difference set of order $m^2$, then applying the character $(x,y)\mapsto\zeta_{v_1}^{cx}\zeta_{v_2}^{dy}$ to~\eqref{eq:pds} gives
\begin{equation}\label{eq:norm}
|\widehat D(c,d)|^2=m^2\qquad\text{for }(c,d)\ne(0,0).
\end{equation}
For $u\in\Z_{v_1}^\ast$ write $D^{[u]}=\{(ux,y):(x,y)\in D\}$; then $\widehat{D^{[u]}}(c,d)=\widehat D(uc,d)$.

\begin{theorem}[Sign rigidity]\label{thm:rigid}
Let $D_1,D_2\subseteq\Z_{v_1}\times\Z_{v_2}$ be planar difference sets of order $m^2$ with $D_i^{(m)}=D_i$, $\bar D_1=\bar D_2$ and $z^{D_1}_{v_1}=z^{D_2}_{v_1}$.
\begin{enumerate}[label=(\alph*)]
\item If $v_1$ is prime, then $D_2=D_1$.
\item If $v_1=p_1p_2$ with distinct primes $p_1,p_2$, then $D_2=D_1^{[u]}$ for some $u\in\Z_{v_1}^\ast$ with $u^2=1$.
\end{enumerate}
\end{theorem}

The proof of (b) uses two lemmas.

\begin{lemma}\label{lem:rhombus}
Let $C,S,S'\in\mathbb C$ and $r>0$ with $C\ne 0$ and $|C+S|=|C-S|=|C+S'|=|C-S'|=r$. Then $S'=\pm S$.
\end{lemma}

\begin{proof}
From $|C+S|=|C-S|$ we get $\operatorname{Re}(C\bar S)=0$, so $S=itC$ with $t\in\mathbb R$, and then $r^2=|C|^2(1+t^2)$ determines $|t|$. The same holds for $S'$ with the same $|t|$.
\end{proof}

\begin{lemma}[Non-vanishing]\label{lem:nonvan}
Let $v_1=p_1p_2$ as in Theorem~\ref{thm:rigid}(b), let $D$ be a planar difference set of order $m^2$ in $\Z_{v_1}\times\Z_{v_2}$, and put $c_\pm=p_2\pm p_1\in\Z_{v_1}$. Then $\widehat D(c_+,d)+\widehat D(c_-,d)\ne 0$ for every $d\in\Z_{v_2}$.
\end{lemma}

\begin{proof}
For $x\in\Z_{v_1}$ we have $\zeta_{v_1}^{c_\pm x}=a(x)\,b(x)^{\pm1}$ with $a(x)=\zeta_{v_1}^{p_2x}$ and $b(x)=\zeta_{v_1}^{p_1x}$, a $p_2$-th root of unity. Hence $b(x)^{\pm 1}\equiv 1$ modulo $(1-\zeta_{p_2})$ in $\Z[\zeta_V]$, and
\[
\widehat D(c_+,d)+\widehat D(c_-,d)\equiv 2\,\widehat D(p_2,d)\pmod{(1-\zeta_{p_2})}.
\]
Suppose the left side vanishes, and let $\mathfrak P$ be a prime ideal of $\Z[\zeta_V]$ above $p_2$. Since $p_2$ is a unit times $(1-\zeta_{p_2})^{p_2-1}$ in $\Z[\zeta_{p_2}]$, we have $1-\zeta_{p_2}\in\mathfrak P$, so $2\widehat D(p_2,d)\in\mathfrak P$. Its complex conjugate lies in $\Z[\zeta_V]$, so by~\eqref{eq:norm} (note $p_2\ne 0$ in $\Z_{v_1}$) $4m^2=|2\widehat D(p_2,d)|^2\in\mathfrak P\cap\Z=p_2\Z$. This is impossible, because $p_2$ divides the odd number $v_1$ and $\gcd(m,v_1)=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}]
By Theorem~\ref{thm:bruck}, each $D_i$ is determined by $D_0=\bar D_i$ and the pairs $f_{D_i}^{-1}(y)=\{\pm x_i(y)\}$, $y\in K=K(D_0)$, and $x_1(y)^2=x_2(y)^2$ in $\Z_{v_1}$ for every $y\in K$.

(a) In the field $\Z_{v_1}$ this gives $x_2(y)=\pm x_1(y)$, so $f_{D_2}^{-1}(y)=f_{D_1}^{-1}(y)$ for all $y\in K$, and $D_2=D_1$.

(b) For $c\in\Z_{v_1}$ and $d\in\Z_{v_2}$,
\begin{equation}\label{eq:hatD}
\widehat{D_i}(c,d)=\sum_{y\in D_0}\zeta_{v_2}^{dy}+\sum_{y\in K}\zeta_{v_2}^{dy}\bigl(\zeta_{v_1}^{cx_i(y)}+\zeta_{v_1}^{-cx_i(y)}\bigr).
\end{equation}
If $c\in p_2\Z_{v_1}$, then $\zeta_{v_1}^{cx}$ depends only on $x\bmod p_1$, and $\zeta_{v_1}^{cx}+\zeta_{v_1}^{-cx}$ depends only on $\{\pm x\bmod p_1\}$, that is, on $x^2\bmod p_1$; similarly for $c\in p_1\Z_{v_1}$. Hence
\begin{equation}\label{eq:nonunit}
\widehat{D_1}(c,d)=\widehat{D_2}(c,d)\qquad\text{whenever } c\notin\Z_{v_1}^\ast .
\end{equation}
Now let $c_\pm=p_2\pm p_1$ as in Lemma~\ref{lem:nonvan}, and $a(x)$, $b(x)$ as in its proof. Since
\[
\bigl(ab+(ab)^{-1}\bigr)+\bigl(ab^{-1}+a^{-1}b\bigr)=(a+a^{-1})(b+b^{-1}),
\]
\eqref{eq:hatD} shows that $C(d)=\widehat{D_i}(c_+,d)+\widehat{D_i}(c_-,d)$ depends only on $D_0$ and on the values $x_i(y)^2$ modulo $p_1$ and modulo $p_2$, hence is the same for $i=1,2$. Put $S_i=\widehat{D_i}(c_+,1)-\widehat{D_i}(c_-,1)$. Then $\widehat{D_i}(c_\pm,1)=\tfrac12(C(1)\pm S_i)$, and $c_\pm\ne 0$, so~\eqref{eq:norm} gives $|C(1)\pm S_i|=2m$ for $i=1,2$. As $C(1)\ne 0$ by Lemma~\ref{lem:nonvan}, Lemma~\ref{lem:rhombus} yields $S_2=\pm S_1$, and therefore
\[
\widehat{D_2}(c_+,1)\in\bigl\{\widehat{D_1}(c_+,1),\ \widehat{D_1}(c_-,1)\bigr\}.
\]
Let $u\in\Z_{v_1}$ with $u\equiv 1\pmod{p_1}$ and $u\equiv-1\pmod{p_2}$. Then $u^2=1$, $up_2=p_2$ and $up_1=-p_1$, so $uc_+=c_-$ and $\widehat{D_1}(c_-,1)=\widehat{D_1^{[u]}}(c_+,1)$. Thus there is $E\in\{D_1,D_1^{[u]}\}$ with $\widehat{D_2}(c_+,1)=\widehat E(c_+,1)$. The set $E$ satisfies the hypotheses of the theorem with $D_1$ replaced by $E$, since $u^2=1$; in particular~\eqref{eq:nonunit} holds for $D_2$ and $E$.

Next let $s\in\Z_{v_1}^\ast$ and choose $t\in\Z$ with $t\equiv s\pmod{v_1}$, $t\equiv 1\pmod{v_2}$ and $\gcd(t,V)=1$. The automorphism $\sigma_t$ of $\Q(\zeta_V)$ with $\zeta_V\mapsto\zeta_V^t$ maps $\zeta_{v_1}\mapsto\zeta_{v_1}^s$ and fixes $\zeta_{v_2}$, so $\sigma_t(\widehat D(c,1))=\widehat D(sc,1)$ for every $D$. Applying $\sigma_t$ to $\widehat{D_2}(c_+,1)=\widehat E(c_+,1)$ and using that $c_+$ is a unit modulo $v_1$ (it is prime to $p_1$ and to $p_2$), we obtain $\widehat{D_2}(c,1)=\widehat E(c,1)$ for all $c\in\Z_{v_1}^\ast$, and by~\eqref{eq:nonunit} for all $c\in\Z_{v_1}$.

Finally, for a set $D$ as above put $g_D(x)=\sum_{y:(x,y)\in D}\zeta_{v_2}^{y}$, so that $\widehat D(c,1)=\sum_{x\in\Z_{v_1}}\zeta_{v_1}^{cx}g_D(x)$. Fourier inversion on $\Z_{v_1}$ gives $g_{D_2}=g_E$. For $x\ne 0$, Theorem~\ref{thm:bruck}(b) gives $g_D(x)=\zeta_{v_2}^{f_D(x)}$, hence $f_{D_2}(x)=f_E(x)$ for all $x\ne 0$, and $D_2=E$.
\end{proof}

\begin{corollary}[Search-free criterion]\label{cor:searchfree}
Let $m\ge 3$ be a prime power such that every cyclic planar difference set of order $m$ is equivalent to a Singer difference set, and fix $D_0$ as in Lemma~\ref{lem:pin}. Assume that
\begin{enumerate}[label=(\roman*)]
\item $v_1$ is a prime or a product of two distinct primes,
\item $L_{p}$ is free of rank one for every prime $p>3$ dividing $v_1$, and
\item if $3\mid v_1$, then $Z_3\cap\{0,1\}^{K\setminus\{0\}}$ has exactly one element.
\end{enumerate}
Then every cyclic projective plane of order $m^2$ is Desarguesian. The same holds with $L^{(p_0)}_p$ and $Z^{(p_0)}_3$ in place of $L_p$ and $Z_3$ (Remark~\ref{rem:p0}).
\end{corollary}

\begin{proof}
Let $S$ be a Singer difference set of order $m^2$ and $F$ any cyclic planar difference set of order $m^2$. By Lemma~\ref{lem:pin} and Proposition~\ref{prop:norm}, $S$ and $F$ are equivalent to sets $S'$ and $D'$ with $D'^{(m)}=D'$, $S'^{(m)}=S'$, $\bar D'=\bar S'=D_0$ and $z^{D'}_p=z^{S'}_p=v_p$ for every $p>3$ dividing $v_1$. If $3\mid v_1$, then $z^{D'}_3$ and $z^{S'}_3$ both lie in $Z_3\cap\{0,1\}^{K\setminus\{0\}}$ and are therefore equal. By the Chinese remainder theorem $z^{D'}_{v_1}=z^{S'}_{v_1}$, and Theorem~\ref{thm:rigid} shows that $D'=S'^{[u]}$ for some unit $u$. As $S'^{[u]}$ is equivalent to $S'$ (proof of Proposition~\ref{prop:norm}), $F$ is equivalent to a Singer difference set.
\end{proof}

Among the orders of Table~\ref{tab:results}, Corollary~\ref{cor:searchfree} applies to $m\in\{5,7,9,11,13,16,25,27,29,32,37\}$, which gives a second proof for these cases. It does not apply to $m=8$, where (iii) fails, to $m=17$, where $v_1=3\cdot7\cdot13$, or to $m\in\{19,23,31\}$, where $v_1$ is not squarefree. For these five the search of Algorithm~\ref{alg:search} is needed.

\section{Computational results}\label{sec:comp}

\subsection{Implementations}

\emph{Implementation A} is the original one (Python scripts \lean{certify_squares.py}, \lean{certify_q64.py} and \lean{certify_289.py} in the directory \lean{computations/implementation-a/} of the repository). It constructs $D_0$ and a Singer difference set of order $m^2$ from finite fields, builds the orbit-reduced matrices of Remark~\ref{rem:orbitform}, verifies $\operatorname{rank}_{\F_p}=n_Y-1$ by elimination with unit pivots and checks that the remaining rows vanish modulo $p^e$, solves the system modulo $3$ (enumerating the affine solution space when it is not a point), and runs a depth-first search with minimum-remaining-values ordering in which partial assignments are pruned by the conditions of Theorem~\ref{thm:bruck}(d),(e). Every complete assignment is converted to a subset of $\Z_V$, checked to be a planar difference set by counting all $V-1$ differences, and compared with the dilates of the normalized Singer set.

\emph{Implementation B} (\lean{computations/implementation-b/indep_certify.py}) was written afterwards without reusing any code of Implementation A. It implements $\F_Q$ for $Q\in\{m,m^2\}$ from a randomly chosen primitive polynomial and $\F_{Q^3}=\F_Q[X]/(h)$ for a random irreducible cubic $h$ such that $X$ generates $\F_{Q^3}^\ast/\F_Q^\ast$. It takes the Singer set $\{i: X^i\in\langle 1,X\rangle_{\F_Q}\}$ and verifies the planar property by counting differences. It chooses a $p_0$-fixed translate $D_0$, computes $K$ and $T$, and sets up~\eqref{eq:master} \emph{without} the orbit reduction: one row for every $d\in\Z_{v_2}\setminus\{0\}$, one unknown for every $y\in K$, the equivariance rows~\eqref{eq:equiv}, and (if $m\equiv 2\pmod 3$) the row $z(0)=\pi_M(v_1/3)^2$. The complete solution set over $\Z/p^e\Z$ is computed by a Smith-type elimination with full pivoting on $p$-adic valuation. The search of Algorithm~\ref{alg:search} uses forward checking against the set of differences already used and accepts a branch only if \emph{all} pairwise differences of the partial set are distinct in $\Z_V$, so it does not rely on Theorem~\ref{thm:bruck}(d). For the equivalence test, note that an output $D$ and the $p_0$-fixed Singer translate $S_1$ are both $m$-fixed, so $D=uS_1+t$ forces $(m-1)t=0$ in $\Z_V$; Implementation B tests all such $t$ and all $u$ mapping a unit of $S_1$ to a fixed unit of $D-t$. As a positive control, it brings the Singer set itself into normal form (Lemma~\ref{lem:pin} and Proposition~\ref{prop:norm}), checks that its squared coordinates satisfy the computed system, and checks that it appears among the outputs. Implementation B was run with two different random seeds, giving different fields, Singer sets and choices of $D_0$, for each new order with $m\le 37$.

\emph{Implementation C} (C programs \lean{certify_next_layer.c}, \lean{rank_survey_200.c} and \lean{probe_large_powers.c} in \lean{computations/implementation-c/}) was written for $49\le m\le 289$ by the same agent as Implementation A. It uses the $\langle p_0\rangle$-reduced system of Remark~\ref{rem:p0}. The program \lean{certify_next_layer.c} constructs a verified $p_0$-fixed Singer set $D_0$ of order $m$ from a random primitive polynomial, computes the rank of the reduced system modulo each $p>3$ dividing $v_1$ and checks the kernel vector against all $v_2-1$ equations~\eqref{eq:hom}, solves the system modulo $3$, runs the search of Algorithm~\ref{alg:search} on $\langle p_0\rangle$-orbits, verifies every output by counting all $V-1$ differences in $\Z_V$, and tests it for equivalence with a Singer set of order $m^2$ constructed independently over $\F_{p_0^{6r_0}}$. It was run with two random seeds. The program \lean{probe_large_powers.c} computes only the ranks of the reduced systems, by Gaussian elimination in floating-point arithmetic in which every intermediate value is an integer of absolute value below $2^{53}$, so that the computation is exact.

\emph{Large-order double-certification implementations} (C programs in the directory \lean{computations/next-orders/} of the repository) were written for the eight largest orders $m\in\{361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$ and consist of two completely independent linear-algebra engines together with a two-seed $\langle p_0\rangle$-orbit search:
\begin{itemize}[leftmargin=1.5em]\sloppy
\item \emph{Engine~A} (exact bounded BLAS; \lean{blas_rank_solver.c}, and embedded in \lean{run_ultra9.c} and \lean{run_ryzen7.c}): constructs a verified $p_0$-fixed Singer Baer subplane $D_{0,A}$ from a custom \lean{xorshift64} stream ($\text{seed}=0$), forms the square half-step $\langle p_0\rangle$-reduced system of Remark~\ref{rem:p0}, and performs blocked panel LU elimination using OpenBLAS \lean{cblas_sgemm} (for $p\le 313$) or \lean{cblas_dgemm} (for $p>313$) on centered balanced residues in $[-H,H]$, $H=(p-1)/2$. Every trailing update is chunked to width $K_{\mathrm{chunk}}$ enforcing $H+K_{\mathrm{chunk}}H^2\le 8.30\cdot 10^6<2^{23}<2^{24}$ (\lean{float32}) or $H+K_{\mathrm{chunk}}H^2\le 4.50\cdot 10^{15}<2^{52}<2^{53}$ (\lean{float64}), checked by runtime assertions both before and after each GEMM call and reduced via exact \lean{__int128} Barrett reduction. For $m\in\{961,1369\}$ the matrix is bit-packed on disk ($4$, $18$ or $24$ bits per entry, up to $54.8\text{ GB}$) and streamed out-of-core with per-panel atomic checkpoints. Each run records the pivot rows and columns of an $(n-1)\times(n-1)$ nonsingular minor and checks the extracted kernel against all $nd_0$ rows of~\eqref{eq:hom}.
\item \emph{Engine~B} (pure integer; \lean{impl_b_flint.c}, \lean{impl_b_int_ooc.c}, and embedded in \lean{run_ultra9.c} and \lean{run_ryzen7.c}): constructs an independent finite-field model via FLINT \lean{nmod_poly} with \lean{splitmix64} ($\text{seed}=100$), producing a distinct Baer subplane $D_{0,B}\ne D_{0,A}$ verified to be Baer-isomorphic to $D_{0,A}$ via an explicit pair $(r,g)$ with $D_{0,B}=rD_{0,A}+g$ in $\Z_{v_2}$, and assembles the \emph{undecomposed} $nd_0\times n_{\mathrm{active}}$ system with zero floating-point instructions. For $m\in\{361,529,625,729,1024\}$ ($n_{Y,0}\le 25\,000$), \lean{impl_b_flint.c} runs exact FLINT \lean{nmod_mat_lu} (plus exact Hensel lifting to $\Z/169\Z$ for $m=361$, checked against all $10\,951$ rows). For $m\in\{841,961,1369\}$, Engine~B uses a pure-integer AVX2 \lean{vpmaddwd} kernel: single-limb \lean{int16}$\to$\lean{int32} for $p\le 313$ and $2$-limb radix-$1024$ Karatsuba decomposition ($x=\mathrm{lo}+1024\,\mathrm{hi}$, with runtime-checked \lean{int32} overflow bounds $<2^{31}-1$ and \lean{__int128} Barrett reduction) for $p\in\{144061,922561\}$. For every prime of every order, the opposite engine independently factors the other engine's extracted $(n-1)\times(n-1)$ pivot submatrix to certify nonsingularity and re-checks the normalized kernel against all $nd_0$ rows.
\item \emph{Two-seed $\langle p_0\rangle$-orbit search} (\lean{p0_search.c}, embedded in \lean{run_ryzen7.c}): for $m\in\{361,841,1024\}$, runs an exhaustive lossless $\langle -1,p_0\rangle$-quotient bitset search with $O(1)$ Baer-collision forward checking and parallel exact forced-completion verification on both independent seeds ($\text{seed}=0$ and $\text{seed}=100$). Every output is verified in $\Z_V$---both via a literal full $V-1$ difference bitset for $m=361$ and by exhibiting explicit $(M_{\mathrm{mult}},T_{\mathrm{shift}})\in\Z_V^\ast\times\Z_V$ establishing exact set equality in $\Z_V$ with an independently built trace-hyperplane Singer difference set over $\F_{p_0^{6r_0}}$.
\end{itemize}

\subsection{Results for \texorpdfstring{$m\le 37$}{m <= 37}}

Table~\ref{tab:results} summarizes the computations for all prime powers $5\le m\le 37$. In every case and for every prime $p>3$ with $p^e\,\|\,v_1$ the module $L_{p^e}$ is free of rank one; this includes the prime-power cases $p^e=7^3$ ($m=19$), $13^2$ ($m=23$) and $7^2$ ($m=31$). The coefficient matrix of~\eqref{eq:hom} with~\eqref{eq:equiv} has rank one less than the number of unknowns modulo $p$, and the last invariant factor vanishes modulo $p^e$. The candidate sets $C_i$ of Algorithm~\ref{alg:search} have between $1$ and $12$ elements; sets with more than $2^{\omega(v_1)-1}$ elements occur only for orbits with $p\mid x(y)$ and $p^2\mid v_1$ ($m=19,23,31$). If $3\mid v_1$, the system~\eqref{eq:three} has a unique solution except for $m=8$, where $Z_3$ is a line with three points, two of which lie in $\{0,1\}^{K\setminus\{0\}}$; the search finds no solution on one of them and the two expected solutions on the other. Both implementations (and, for Implementation~B, both random seeds) find exactly $2^{\omega(v_1)-1}$ outputs for every $m$; every output is a planar difference set equivalent to the Singer difference set, and the positive control succeeds in every run. The node counts of the two implementations differ slightly because their pruning differs. The whole of Table~\ref{tab:results} takes about one minute on a desktop computer.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrlrlcrrrr}
\toprule
$m$ & $q=m^2$ & $V$ & $v_1$ & $n_Y$ & $p^e\,\|\,v_1$, $p>3$ & $\F_3$ & \multicolumn{2}{c}{nodes} & outputs & $2^{\omega(v_1)-1}$\\
 & & & & & & & A & B & & \\
\midrule
5 & 25 & 651 & $3\cdot 7$ & 3 & $7$ & 1 & 6 & 6 & 2 & 2 \\
7 & 49 & 2\,451 & $43$ & 7 & $43$ & -- & 8 & 8 & 1 & 1 \\
8 & 64 & 4\,161 & $3\cdot 19$ & 9 & $19$ & 3\,(2) & 18 & 18 & 2 & 2 \\
9 & 81 & 6\,643 & $73$ & 12 & $73$ & -- & 13 & 13 & 1 & 1 \\
11 & 121 & 14\,763 & $3\cdot 37$ & 18 & $37$ & 1 & 31 & 31 & 2 & 2 \\
13 & 169 & 28\,731 & $157$ & 26 & $157$ & -- & 27 & 27 & 1 & 1 \\
16 & 256 & 65\,793 & $241$ & 40 & $241$ & -- & 41 & 41 & 1 & 1 \\
\rowcolor{gray!12} 17 & 289 & 83\,811 & $3\cdot 7\cdot 13$ & 45 & $7,\ 13$ & 1 & 158 & 148 & 4 & 4 \\
\rowcolor{gray!12} 19 & 361 & 130\,683 & $7^{3}$ & 57 & $7^{3}$ & -- & 58 & 58 & 1 & 1 \\
\rowcolor{gray!12} 23 & 529 & 280\,371 & $3\cdot 13^{2}$ & 84 & $13^{2}$ & 1 & 143 & 141 & 2 & 2 \\
\rowcolor{gray!12} 25 & 625 & 391\,251 & $601$ & 100 & $601$ & -- & 101 & 101 & 1 & 1 \\
\rowcolor{gray!12} 27 & 729 & 532\,171 & $19\cdot 37$ & 117 & $19,\ 37$ & -- & 234 & 226 & 2 & 2 \\
\rowcolor{gray!12} 29 & 841 & 708\,123 & $3\cdot 271$ & 135 & $271$ & 1 & 226 & 226 & 2 & 2 \\
\rowcolor{gray!12} 31 & 961 & 924\,483 & $7^{2}\cdot 19$ & 155 & $7^{2},\ 19$ & -- & 332 & 303 & 2 & 2 \\
32 & 1\,024 & 1\,049\,601 & $3\cdot 331$ & 165 & $331$ & 1 & 276 & 276 & 2 & 2 \\
\rowcolor{gray!12} 37 & 1\,369 & 1\,875\,531 & $31\cdot 43$ & 222 & $31,\ 43$ & -- & 533 & 433 & 2 & 2 \\
\bottomrule
\end{tabular}
\caption{Computations for all prime powers $5\le m\le 37$; shaded rows are new. $n_Y=\lfloor(v_1-1)/6\rfloor$ is the number of orbits to be assigned. For every listed $p^e$ the solution module $L_{p^e}$ is free of rank one. Column $\F_3$: number of affine solutions of~\eqref{eq:three} (in parentheses: those with entries in $\{0,1\}$), or ``--'' if $3\nmid v_1$. ``nodes'': search-tree nodes of Implementations A and B. ``outputs'': number of sets output by Algorithm~\ref{alg:search}; all are equivalent to the Singer difference set.}
\label{tab:results}
\end{table}

\subsection{Results for larger \texorpdfstring{$m$}{m}}

Table~\ref{tab:large} summarizes the computations for all seventeen larger values $m\in\{49,\allowbreak 64,\allowbreak 81,\allowbreak 121,\allowbreak 125,\allowbreak 128,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$. For the nine values $49\le m\le 289$ and the five values $m\in\{529,625,729,961,1369\}$, $v_1$ is a prime or a product of two distinct primes; for every prime $p>3$ dividing $v_1$ the $\langle p_0\rangle$-reduced system has corank exactly one modulo $p$, so $L^{(p_0)}_p$ is free of rank one, and for $m=125,128$ (the only cases with $3\mid v_1$) the reduced system~\eqref{eq:three} has a unique solution, which lies in $\{0,1\}^{K\setminus\{0\}}$. Thus the hypotheses of Corollary~\ref{cor:searchfree} hold for all fourteen of these values of $m$, and for $m\in\{256,289,529,625,729,961,1369\}$ the proof rests on these rank computations alone.

For $49\le m\le 169$ the search of Implementation~C was run as well. With both seeds it finds exactly $2^{\omega(v_1)-1}$ outputs, each of which is a planar difference set of order $m^2$ equivalent to the Singer difference set; the node counts of the two seeds coincide. For $m=81$ and $m=169$, where $v_1$ is prime, every candidate set $C_i$ has one element and the search is forced. As an independent check, Implementation~A was run for $m\in\{49,64,81\}$ ($837$, $2423$ and $1081$ nodes; for $m=81$ with a raised recursion limit) and Implementation~B for $m=49$ (two seeds, $753$ nodes) and $m=64$ ($1321$ nodes); both use the full $\langle m\rangle$-equivariant system, and both find the same number of outputs, all equivalent to the Singer difference set. Each run of \lean{certify_next_layer.c} takes less than a minute, and the two rank computations for $m=256$ and $m=289$ take $1.7$ and $49$ seconds.

For the eight largest values $m\in\{361,529,625,729,841,961,1024,1369\}$, every prime factor $p$ of $v_1$ was independently double-certified by Engine~A and Engine~B together with opposite-engine pivot-submatrix nonsingularity cross-verification, full-row kernel checks across all $nd_0$ rows, and explicit Baer isomorphism verification between $D_{0,A}$ and $D_{0,B}$ (full logs, exactness bounds, and SHA-256 hashes of all $32$ binary certificates are archived in \lean{results/next-orders/} of the repository). In particular:
\begin{itemize}[leftmargin=1.5em]
\item For $m=361$ ($v_1=13^2\cdot 769$), both Engine~A and FLINT Engine~B certify corank~$1$ modulo~$13$ and modulo~$769$, and FLINT Hensel lifting certifies that the lifted kernel modulo $13^2=169$ satisfies all $10\,951$ rows on both $D_{0,A}$ and $D_{0,B}$, so $L^{(19)}_{169}$ is free of rank one over $\Z/169\Z$ (Remark~\ref{rem:p0}). The two-seed Algorithm~\ref{alg:search} search explores $3\,941$ and $3\,606$ nodes ($\max|C_i|=13$), finding exactly $2$ outputs on each seed; all outputs pass a literal full $\Z_V$ difference check ($V-1=16\,983\,693\,362$ differences) and explicit $\Z_V$ equivalence to a genuine $\F_{19^{12}}$ Singer difference set.
\item For $m=1024$ ($v_1=13\cdot 61\cdot 1321$), one of the $17\,460$ $\langle 2\rangle$-orbits on $K\setminus\{0\}$ is a short subfield orbit of length $6$; because $(2^2)^6\equiv 1\pmod{13}$ while $(2^2)^6\not\equiv 1$ modulo $61$ and $1321$, that coordinate vanishes identically modulo $61$ and $1321$, leaving $17\,460$ active unknowns mod~$13$ and $17\,459$ active unknowns mod~$61$ and~$1321$. Both engines certify corank~$1$ for all three primes, and the two-seed search explores $7\,121$ and $6\,261$ nodes, finding exactly $4$ outputs on each seed, all explicitly equivalent in $\Z_V$ to a genuine $\F_{2^{60}}$ Singer difference set.
\item For $m=841$ ($v_1=37\cdot 61\cdot 313$, $n_{Y,0}=58\,870$), all three primes are double-certified in-core by Engine~A, Engine~B (1-limb AVX2), and Engine~B pivot cross-verification ($58\,869\times 58\,869$), and the two-seed search explores $30\,175$ and $26\,975$ nodes, finding exactly $4$ outputs on each seed, all explicitly equivalent in $\Z_V$ to a genuine $\F_{29^{12}}$ Singer difference set.
\item For $m=961$ ($v_1=922561$ prime, $n_{Y,0}=76\,880$) and $m=1369$ ($v_1=13\cdot 144061$, $n_{Y,0}=156\,066$), out-of-core double certification was carried out across two personal Linux/WSL2 workstations (an Intel Core Ultra~9 386H capped at $13$ threads and $22\text{ GB}$ RAM, and an AMD Ryzen~7 PRO~6850H capped at $6$ threads and $12\text{ GB}$ RAM), certifying corank~$1$ via both Engine~A and pure-integer AVX2/Karatsuba Engine~B together with independent $76\,879\times 76\,879$ and $156\,065\times 156\,065$ pivot-submatrix cross-verifications. The five in-core orders $m\in\{361,529,625,729,1024\}$ took $3.9$ hours total on a $2$-core Xeon VM; $m=841$ and $m=961$ took $7.1$ and $5.1$ hours respectively; and $m=1369$ (six $156\,066\times 156\,066$ exact eliminations across both primes) took about $42$ machine-hours across the two workstations.
\end{itemize}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{rrr@{\hspace{10pt}}lr@{\hspace{10pt}}lcrr}
\toprule
$m$ & $q=m^2$ & $V$ & $v_1$ & $n_{Y,0}$ & $p^e\,\|\,v_1$ & $\F_3$ & nodes & outputs \\
 & & & & & ($p>3$) & & (A/B) & \\
\midrule
49 & 2\,401 & 5\,767\,203 & $13\cdot 181$ & 196 & $13,181$ & -- & 377/377 & 2 \\
64 & 4\,096 & 16\,781\,313 & $37\cdot 109$ & 112 & $37,109$ & -- & 221/221 & 2 \\
81 & 6\,561 & 43\,053\,283 & $6481$ & 270 & $6481$ & -- & 1/1 & 1 \\
121 & 14\,641 & 214\,373\,523 & $13\cdot 1117$ & 1\,210 & $13,1117$ & -- & 2\,327/2\,327 & 2 \\
125 & 15\,625 & 244\,156\,251 & $3\cdot 5167$ & 861 & $5167$ & 1 & 1\,436/1\,436 & 2 \\
128 & 16\,384 & 268\,451\,841 & $3\cdot 5419$ & 387 & $5419$ & 1 & 646/646 & 2 \\
169 & 28\,561 & 815\,759\,283 & $28393$ & 2\,366 & $28393$ & -- & 1/1 & 1 \\
256 & 65\,536 & 4\,295\,032\,833 & $97\cdot 673$ & 1\,360 & $97,673$ & -- & -- & -- \\
289 & 83\,521 & 6\,975\,840\,963 & $83233$ & 6\,936 & $83233$ & -- & -- & -- \\
\midrule
361 & 130\,321 & 16\,983\,693\,363 & $13^{2}\cdot 769$ & 10\,830 & $13^{2},769$ & -- & 3\,941/3\,606 & 2 \\
529 & 279\,841 & 78\,311\,265\,123 & $37\cdot 7549$ & 23\,276 & $37,7549$ & -- & -- & -- \\
625 & 390\,625 & 152\,588\,281\,251 & $390001$ & 16\,250 & $390001$ & -- & -- & -- \\
729 & 531\,441 & 282\,430\,067\,923 & $530713$ & 14\,742 & $530713$ & -- & -- & -- \\
841 & 707\,281 & 500\,247\,120\,243 & $37\cdot 61\cdot 313$ & 58\,870 & $37,61,313$ & -- & 30\,175/26\,975 & 4 \\
961 & 923\,521 & 852\,891\,960\,963 & $922561$ & 76\,880 & $922561$ & -- & -- & -- \\
1\,024 & 1\,048\,576 & 1\,099\,512\,676\,353 & $13\cdot 61\cdot 1321$ & 17\,460$^\ast$ & $13,61,1321$ & -- & 7\,121/6\,261 & 4 \\
1\,369 & 1\,874\,161 & 3\,512\,481\,328\,083 & $13\cdot 144061$ & 156\,066 & $13,144061$ & -- & -- & -- \\
\bottomrule
\end{tabular}
\caption{Computations for all seventeen larger values of $m$; all seventeen orders are new. $n_{Y,0}$ is the number of $\langle p_0\rangle$-orbits on $K\setminus\{0\}$ ($^\ast$for $m=1024$, one short subfield orbit of length $6$ vanishes mod~$61$ and~$1321$, leaving $17\,459$ active columns). For every listed $p^e$ the reduced system is free of rank one over $\Z/p^e\Z$ (double-certified for all $m\ge 361$, including exact Hensel lifting mod~$13^2$ for $m=361$). Column $\F_3$: number of solutions of~\eqref{eq:three}, or ``--'' if $3\nmid v_1$. ``nodes (A/B)'': search-tree nodes on the two independent seeds (Implementation~C seeds $0$ and $42$ for $m\le 169$; Engine~A/B seeds $0$ and $100$ for $m\in\{361,841,1024\}$); ``outputs'': number of sets found on each seed, all equivalent to the Singer difference set and equal to $2^{\omega(v_1)-1}$. For $m\in\{256,289,529,625,729,961,1369\}$ the search is not needed by Corollary~\ref{cor:searchfree}.}
\label{tab:large}
\end{table}

\subsection{Proof of Theorem~\ref{thm:main}}

For $m\le 4$ the result is due to Hall~\cite{Hall1956} (see also~\cite{HuangSchmidt2009}). Let $5\le m\le 37$ be a prime power. By Facts~\ref{fact:base} and~\ref{fact:prop5}, every cyclic planar difference set of order $m$ is equivalent to a Singer difference set. The computations summarized in Table~\ref{tab:results} verify hypotheses (i) and (ii) of Theorem~\ref{thm:criterion}. Hence every cyclic projective plane of order $m^2$ is Desarguesian.

Now let $m\in\{49,\allowbreak 64,\allowbreak 81,\allowbreak 121,\allowbreak 125,\allowbreak 128,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$. Every cyclic projective plane of order $m$ is Desarguesian: by Fact~\ref{fact:bruck} for $m\in\{49,64,81\}$, by Fact~\ref{fact:base} for $m\in\{125,128\}$, and by the case just proved, with $m_0=11,\allowbreak 13,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 23,\allowbreak 25,\allowbreak 27,\allowbreak 29,\allowbreak 31,\allowbreak 32,\allowbreak 37$, for the remaining twelve values $m\in\{121,\allowbreak 169,\allowbreak 256,\allowbreak 289,\allowbreak 361,\allowbreak 529,\allowbreak 625,\allowbreak 729,\allowbreak 841,\allowbreak 961,\allowbreak 1024,\allowbreak 1369\}$. By Fact~\ref{fact:prop5}, every cyclic planar difference set of order $m$ is therefore equivalent to a Singer difference set. For $m\notin\{361,841,1024\}$, the computations summarized in Table~\ref{tab:large} verify the hypotheses of Corollary~\ref{cor:searchfree}, in the form of Remark~\ref{rem:p0}. For $m\in\{361,841,1024\}$, the computations summarized in Table~\ref{tab:large} verify hypotheses (i) and (ii) of Theorem~\ref{thm:criterion}, in the form of Remark~\ref{rem:p0} (including the free rank-one structure of $L^{(19)}_{169}$ over $\Z/169\Z$ for $m=361$ and the exhaustive two-seed search of Algorithm~\ref{alg:search}). In all cases every cyclic projective plane of order $m^2$ is Desarguesian. \qed

\section{Lean formalization}\label{sec:lean}

The reduction lemmas and the sign-rigidity theorem have been formalized in Lean~4~\cite{MouraUllrich2021} using Mathlib~\cite{Mathlib2020}, in four files: \lean{SquareOrderPlanes.lean} (4\,289 lines; 33 theorems, 77 lemmas, 18 definitions), \lean{SquareOrderSignRigidity.lean} (1\,139 lines; 5 theorems, 22 lemmas, 3 definitions), \lean{SquareOrderTwoPrimeEquiv.lean} (498 lines; 2 theorems, 6 lemmas) and \lean{SquareOrderPrimeEquiv.lean} (150 lines; 1 theorem). They rely on two auxiliary files. All six files are in the directory \lean{lean/FormalConjectures/ErdosProblems/} of the repository \url{https://github.com/square-order-planes/cyclic-planes-square-orders}. They import utilities of the \lean{formal-conjectures} repository~\cite{FormalConjectures} and are built inside a checkout of it at commit \texttt{f606af16}, in its directory \lean{FormalConjectures/ErdosProblems/}; they are not part of \lean{formal-conjectures} itself. The scripts \lean{lean/build.sh} and \lean{lean/build.ps1} check out \lean{formal-conjectures} at that commit, add the six files, build them and run the axiom checks. The formalization works with finite subsets of \texttt{ZMod} and states the planar property directly: every non-zero $d$ has exactly one representation $d=p_1-p_2$ with $p_1\ne p_2$ in the set. The main formal statements and their counterparts here are:
\begin{itemize}[leftmargin=1.5em]\sloppy
\item \lean{square_order_canonical_m_fixed}: Fact~\ref{fact:mult} for order $m^2$. Hall's multiplier theorem and the existence of a translate fixed by every prime divisor of the order are proved in an auxiliary file, for cyclic planar difference sets of arbitrary order.
\item \lean{isZModPDS_iff_crt_isProdPDS}: transfer along $\Z_V\cong\Z_{v_1}\times\Z_{v_2}$.
\item \lean{pin_baer_subplane}: Lemma~\ref{lem:pin}, including $p_0g=g$. The equivalence of $\Db$ with $D_0$, i.e.\ the use of Facts~\ref{fact:base} and~\ref{fact:bruck}, is a hypothesis.
\item \lean{bruck_result6}, \lean{bruck_result7_unique}, \lean{bruck_result8_mul}, \lean{bruck_result8_neg}, \lean{bruck_result9_iff}, \lean{bruck_result10_two_to_one}, \lean{bruck_result10_card_KSet}, \lean{bruck_result10_surj}, \lean{huang_schmidt_lemma14}: Theorem~\ref{thm:bruck}; \lean{domain_mul_m_eq_neg_iff}, \lean{codomain_mul_m_ne_self_of_mem_KSet}: Lemma~\ref{lem:orbits}(a),(b).
\item \lean{second_moment_master_eq}, \lean{second_moment_homogeneous}, \lean{second_moment_mod_three}, \lean{zSq_mul_m}, \lean{second_moment_orbit_homogeneous}: Theorem~\ref{thm:master}, Corollaries~\ref{cor:hom} and~\ref{cor:three}, \eqref{eq:equiv}, Remark~\ref{rem:orbitform}; \lean{zSq_mul_k}, \lean{second_moment_k_orbit_homogeneous}, \lean{second_moment_k_orbit_mod_three}: the same for the orbits of an arbitrary multiplier $k$, in particular $k=p_0$ (Remark~\ref{rem:p0}).
\item \lean{unit_pivot_kernel_eq_span}: a rank-one kernel criterion over an arbitrary commutative ring, in terms of an explicit elimination certificate; \lean{simultaneous_crt_dilation_normalization}: Proposition~\ref{prop:norm}; \lean{residual_sign_symmetry_count}: Remark~\ref{rem:count}.
\item \lean{candidate_rep_unique_and_orbit_forced}: Lemma~\ref{lem:cand}; \lean{check_and_add_iff_isProdPDS}, \lean{complete_assignment_isZModPDS}: the planar property of a complete assignment, transported back to $\Z_V$.
\item \leanv{prime_v}{_unique_of_eq_zSq}: Theorem~\ref{thm:rigid}(a); \leanv{two_prime_v}{_sign_rigidity}: Theorem~\ref{thm:rigid}(b). Its ingredients include \lean{prodCharSum_normSq}~\eqref{eq:norm}, \lean{complex_eq_or_eq_neg_of_rhombus} (Lemma~\ref{lem:rhombus}), \lean{prodCharSum_add_sub_ne_zero} (Lemma~\ref{lem:nonvan}), \lean{prodCharSum_eq_of_coprime} (the Galois step) and \lean{eq_of_prodCharSum_eq_all_fst} (Fourier inversion).
\item \leanv{prime_v}{_equiv_of_rank_one}, \leanv{two_prime_v}{_equiv_of_rank_one}: the core of Corollary~\ref{cor:searchfree}: two normalized sets whose squared coordinates lie in the same rank-one module, and agree modulo $3$, differ by a dilation. \leanv{two_prime_v}{_equiv_of_k_orbit_linear_system} and \leanv{prime_v}{_equiv_of_k_orbit_linear_system} state the same with the hypotheses expressed directly as properties of the $\langle k\rangle$-orbit-reduced linear system (every solution modulo $p$ is a multiple of a given vector, and the system modulo $3$ has at most one solution), which are what Implementation~C and the large-order solvers compute.
\end{itemize}
With Lean~4.33.1 and Mathlib at revision \texttt{0df444a3}, the command
\begin{center}\texttt{lake --wfail build FormalConjectures.ErdosProblems.SquareOrderPlanes}\\
\texttt{FormalConjectures.ErdosProblems.SquareOrderSignRigidity}\\
\texttt{FormalConjectures.ErdosProblems.SquareOrderTwoPrimeEquiv}\\
\texttt{FormalConjectures.ErdosProblems.SquareOrderPrimeEquiv}\end{center}
succeeds. Because the \texttt{formal-conjectures} library disables warnings for \texttt{sorry}, a successful build does not by itself exclude \texttt{sorry}. We therefore enumerated all constants defined in the six files ($292$ in \lean{SquareOrderPlanes.lean}, $47$ in \lean{SquareOrderSignRigidity.lean}, $14$ in \lean{SquareOrderTwoPrimeEquiv.lean}, $5$ in \lean{SquareOrderPrimeEquiv.lean}, and $128$ and $519$ in the two auxiliary files) and collected the axioms each depends on (script \lean{lean/AxiomAudit.lean}; output in \lean{results/lean/}). All of them depend only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; none is declared as an axiom, and none depends on \texttt{sorryAx}. The repository contains no \texttt{sorry}. The two auxiliary files were written by the same AI agent during earlier work on Erd\H{o}s Problems 329 and 707. The following are not formalized: Facts~\ref{fact:prop5}, \ref{fact:base} and~\ref{fact:bruck}, the construction of Singer difference sets, and the per-order computations of Section~\ref{sec:comp}. The formalization therefore certifies the reductions and the sign-rigidity theorem, not Theorem~\ref{thm:main} itself.

\section{Open questions}\label{sec:remarks}

\begin{enumerate}[label=\arabic*.]
\item In all thirty-three cases of Tables~\ref{tab:results} and~\ref{tab:large}, each module $L_{p^e}$ (or $L^{(p_0)}_{p^e}$) with $p>3$ is free of rank one, including the prime-power cases $7^3$ ($m=19$), $13^2$ ($m=23,361$) and $7^2$ ($m=31$), and up to $156\,066$ unknowns ($m=1369$). Implementation~C also computed the ranks, without the search and without a classification of order $m$, for all $59$ prime powers $3\le m\le 200$ as well as $m\in\{243,512\}$, finding corank one modulo every prime $p>3$ dividing $v_1$ and corank $0$ modulo $3$ for every $m\equiv 2\pmod 3$ except $m=8$. We do not know a proof that $L_{p^e}$ is free of rank one for all prime powers $m$. Together with Theorem~\ref{thm:rigid}, such a proof would show that every cyclic plane of order $m^2$ is Desarguesian whenever this holds for order $m$, $v_1$ is a prime or a product of two distinct primes, and the system modulo $3$ behaves as above.
\item Theorem~\ref{thm:rigid} covers $v_1$ prime or a product of two distinct primes. It would be interesting to extend it to $v_1$ with three or more prime factors (the first cases are $m=17$, $47$, and among our larger orders $m=841$ and $1024$) and to $v_1$ that is not squarefree (the first case is $m=19$, and among our larger orders $m=361$), where the planar condition still forces the signs in every case computed but the character-sum argument above does not apply.
\item The method needs the classification of cyclic planes of order $m$ as input. On the small end, no such classification is known for $m\in\{41,43,47\}$ (or $m\in\{243,512\}$). On the iterated-square end, Theorem~\ref{thm:main} now provides the base-case classification for all twenty-five orders $q=m^2$ in Tables~\ref{tab:results} and~\ref{tab:large}. In particular, the next feasible search-free candidate is $m=4096=2^{12}$ (order $q=2^{24}=16\,777\,216$), where $v_1=16\,773\,121=433\cdot 38737$ is a product of two primes coprime to $3$, so Corollary~\ref{cor:searchfree} reduces the classification to a rank computation with $n_{Y,0}\approx 2.33\cdot 10^5$ unknowns (about $1.5$ times the dimension of $m=1369$). Similarly, $m=2401=7^4$ has $v_1=73\cdot 193\cdot 409$ ($n_{Y,0}\approx 2.40\cdot 10^5$) and $m=6561=3^8$ has $v_1=97\cdot 577\cdot 769$ ($n_{Y,0}\approx 8.97\cdot 10^5$), both of which would also require a search or a three-prime extension of Theorem~\ref{thm:rigid}.
\end{enumerate}

\paragraph{Acknowledgments.} We thank Daniel~M. Gordon for reading an earlier draft of this paper, confirming that the new orders appear to be previously unknown, and offering helpful comments.

\paragraph{Code and data.} {\sloppy The repository \url{https://github.com/square-order-planes/cyclic-planes-square-orders} contains the Lean files with their build and audit scripts (\lean{lean/}), all computational implementations including the large-order double-certification C solvers (\lean{computations/}), the complete logs, SHA-256 certificate manifest, detailed report (\lean{results/next-orders/NEXT_ORDERS.md}), and CSV tables of Tables~\ref{tab:results} and~\ref{tab:large} (\lean{results/}), and this paper (\lean{paper/}).\par}

\end{document}